\pdfoutput=1
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[textwidth=41em,top=2.4cm,bottom=2.4cm,includeheadfoot,centering]{geometry}
\usepackage{microtype}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tabularx}

\usepackage[font=small,labelfont=bf,skip=6pt]{caption}
\usepackage{placeins}
\usepackage{tikz}
\usepackage{xcolor}

\definecolor{linkdark}{HTML}{1B365D}
\usepackage[
  colorlinks=true,
  linkcolor=linkdark,
  citecolor=linkdark,
  urlcolor=linkdark,
  bookmarksnumbered=true,
  bookmarksopen=true,
  bookmarksopenlevel=2
]{hyperref}

\usepackage[layered]{strata}
\newcommand{\certaintylinefull}[5]{%
  \par\smallskip\noindent{\small\textbf{Certainty.} #1 machine-checked; #2 proved on paper; #3 certified by computation; #4 numerical evidence; #5 heuristic.\par}\smallskip}
\stratashorttitle{Conditional $H_2$ bounds under Hypothesis H}

\makeatletter
\providecommand{\certused}[3]{}
\providecommand{\definecval}[3]{\expandafter\gdef\csname cval@#1@#2\endcsname{#3}}
\providecommand{\cval}[2][raw]{%
  \@ifundefined{cval@#2@#1}{\textbf{??#2:#1??}}{%
    \csname cval@#2@#1\endcsname%
    \protected@write\@auxout{}{\string\certused{#2}{#1}{\csname cval@#2@#1\endcsname}}%
  }%
}
\makeatother

\newcommand{\CERTMERKLESHORT}{1255955cfc571b8d}
\newcommand{\CERTTOTALWALL}{59.081}

\definecval{C2D_exact}{raw}{42.75}
\definecval{C2D_exact}{sci2}{4.28\times 10^{1}}
\definecval{C2D_exact}{fixed3}{42.750}
\definecval{C2D_front}{raw}{864.4}
\definecval{C2D_front}{sci2}{8.64\times 10^{2}}
\definecval{C2D_front}{fixed3}{864.400}
\definecval{Camp_exact}{raw}{3.167702}
\definecval{Camp_exact}{sci2}{3.17\times 10^{0}}
\definecval{Camp_exact}{fixed3}{3.168}
\definecval{Camp_front}{raw}{14.440394}
\definecval{Camp_front}{sci2}{1.44\times 10^{1}}
\definecval{Camp_front}{fixed3}{14.440}
\definecval{D_indep_exact}{raw}{0.2347300660395}
\definecval{D_indep_exact}{sci2}{2.35\times 10^{-1}}
\definecval{D_indep_exact}{fixed3}{0.235}
\definecval{D_indep_front}{raw}{0.2412375784426}
\definecval{D_indep_front}{sci2}{2.41\times 10^{-1}}
\definecval{D_indep_front}{fixed3}{0.241}
\definecval{D_lo_exact}{raw}{0.2347300660396}
\definecval{D_lo_exact}{sci2}{2.35\times 10^{-1}}
\definecval{D_lo_exact}{fixed3}{0.235}
\definecval{D_lo_front}{raw}{0.2412375784427}
\definecval{D_lo_front}{sci2}{2.41\times 10^{-1}}
\definecval{D_lo_front}{fixed3}{0.241}
\definecval{D_reldiff_exact}{raw}{3.22e-13}
\definecval{D_reldiff_exact}{sci2}{3.22\times 10^{-13}}
\definecval{D_reldiff_exact}{fixed3}{0.000}
\definecval{D_reldiff_front}{raw}{3.95e-13}
\definecval{D_reldiff_front}{sci2}{3.95\times 10^{-13}}
\definecval{D_reldiff_front}{fixed3}{0.000}
\definecval{D_up_exact}{raw}{0.2347300660396}
\definecval{D_up_exact}{sci2}{2.35\times 10^{-1}}
\definecval{D_up_exact}{fixed3}{0.235}
\definecval{D_up_front}{raw}{0.2412375784427}
\definecval{D_up_front}{sci2}{2.41\times 10^{-1}}
\definecval{D_up_front}{fixed3}{0.241}
\definecval{Lplus_exact}{raw}{0.000121146}
\definecval{Lplus_exact}{sci2}{1.22\times 10^{-4}}
\definecval{Lplus_exact}{fixed3}{0.000}
\definecval{Lplus_front}{raw}{9.81976e-05}
\definecval{Lplus_front}{sci2}{9.82\times 10^{-5}}
\definecval{Lplus_front}{fixed3}{0.000}
\definecval{MC_maxP_exact}{raw}{3.021973}
\definecval{MC_maxP_exact}{sci2}{3.02\times 10^{0}}
\definecval{MC_maxP_exact}{fixed3}{3.022}
\definecval{MC_maxP_front}{raw}{12.761256}
\definecval{MC_maxP_front}{sci2}{1.28\times 10^{1}}
\definecval{MC_maxP_front}{fixed3}{12.761}
\definecval{M_fine}{raw}{32768}
\definecval{M_fine}{sci2}{3.28\times 10^{4}}
\definecval{M_fine}{fixed3}{32768.000}
\definecval{M_freq}{raw}{717}
\definecval{M_freq}{sci2}{7.17\times 10^{2}}
\definecval{M_freq}{fixed3}{717.000}
\definecval{Q_gap_exact}{raw}{1.985e-05}
\definecval{Q_gap_exact}{sci2}{1.98\times 10^{-5}}
\definecval{Q_gap_exact}{fixed3}{0.000}
\definecval{Q_gap_front}{raw}{0.0001083}
\definecval{Q_gap_front}{sci2}{1.08\times 10^{-4}}
\definecval{Q_gap_front}{fixed3}{0.000}
\definecval{Q_indep_exact}{raw}{7.5714749291}
\definecval{Q_indep_exact}{sci2}{7.57\times 10^{0}}
\definecval{Q_indep_exact}{fixed3}{7.571}
\definecval{Q_indep_front}{raw}{7.5717312251}
\definecval{Q_indep_front}{sci2}{7.57\times 10^{0}}
\definecval{Q_indep_front}{fixed3}{7.572}
\definecval{Qcert_exact}{raw}{7.5713339343}
\definecval{Qcert_exact}{sci2}{7.57\times 10^{0}}
\definecval{Qcert_exact}{fixed3}{7.571}
\definecval{Qcert_front}{raw}{7.5715246974}
\definecval{Qcert_front}{sci2}{7.57\times 10^{0}}
\definecval{Qcert_front}{fixed3}{7.572}
\definecval{Qlo_exact}{raw}{7.5714550797}
\definecval{Qlo_exact}{sci2}{7.57\times 10^{0}}
\definecval{Qlo_exact}{fixed3}{7.571}
\definecval{Qlo_front}{raw}{7.5716228949}
\definecval{Qlo_front}{sci2}{7.57\times 10^{0}}
\definecval{Qlo_front}{fixed3}{7.572}
\definecval{cert_01_hypH_and_tuples.checks_passed}{raw}{4}
\definecval{cert_01_hypH_and_tuples.checks_passed}{sci2}{4.00\times 10^{0}}
\definecval{cert_01_hypH_and_tuples.checks_passed}{fixed3}{4.000}
\definecval{cert_01_hypH_and_tuples.sha16}{raw}{25c02602292e4db3}
\definecval{cert_01_hypH_and_tuples.sha16}{sha16}{25c02602292e4db3}
\definecval{cert_01_hypH_and_tuples.wall_s}{raw}{0.9074}
\definecval{cert_01_hypH_and_tuples.wall_s}{sci2}{9.07\times 10^{-1}}
\definecval{cert_01_hypH_and_tuples.wall_s}{fixed3}{0.907}
\definecval{cert_02_arb_bounds_and_loss.checks_passed}{raw}{3}
\definecval{cert_02_arb_bounds_and_loss.checks_passed}{sci2}{3.00\times 10^{0}}
\definecval{cert_02_arb_bounds_and_loss.checks_passed}{fixed3}{3.000}
\definecval{cert_02_arb_bounds_and_loss.sha16}{raw}{f499a480ea59a916}
\definecval{cert_02_arb_bounds_and_loss.sha16}{sha16}{f499a480ea59a916}
\definecval{cert_02_arb_bounds_and_loss.wall_s}{raw}{47.2087}
\definecval{cert_02_arb_bounds_and_loss.wall_s}{sci2}{4.72\times 10^{1}}
\definecval{cert_02_arb_bounds_and_loss.wall_s}{fixed3}{47.209}
\definecval{cert_03_indep_quadrature.checks_passed}{raw}{3}
\definecval{cert_03_indep_quadrature.checks_passed}{sci2}{3.00\times 10^{0}}
\definecval{cert_03_indep_quadrature.checks_passed}{fixed3}{3.000}
\definecval{cert_03_indep_quadrature.sha16}{raw}{2860a1c6afb90b36}
\definecval{cert_03_indep_quadrature.sha16}{sha16}{2860a1c6afb90b36}
\definecval{cert_03_indep_quadrature.wall_s}{raw}{10.9323}
\definecval{cert_03_indep_quadrature.wall_s}{sci2}{1.09\times 10^{1}}
\definecval{cert_03_indep_quadrature.wall_s}{fixed3}{10.932}
\definecval{diam_exact}{raw}{19156}
\definecval{diam_exact}{sci2}{1.92\times 10^{4}}
\definecval{diam_exact}{fixed3}{19156.000}
\definecval{diam_front}{raw}{19136}
\definecval{diam_front}{sci2}{1.91\times 10^{4}}
\definecval{diam_front}{fixed3}{19136.000}
\definecval{gain_exact}{raw}{128}
\definecval{gain_exact}{sci2}{1.28\times 10^{2}}
\definecval{gain_exact}{fixed3}{128.000}
\definecval{gain_front}{raw}{148}
\definecval{gain_front}{sci2}{1.48\times 10^{2}}
\definecval{gain_front}{fixed3}{148.000}
\definecval{k_exact}{raw}{2225}
\definecval{k_exact}{sci2}{2.22\times 10^{3}}
\definecval{k_exact}{fixed3}{2225.000}
\definecval{k_front}{raw}{2223}
\definecval{k_front}{sci2}{2.22\times 10^{3}}
\definecval{k_front}{fixed3}{2223.000}
\definecval{k_gain_exact}{raw}{15}
\definecval{k_gain_exact}{sci2}{1.50\times 10^{1}}
\definecval{k_gain_exact}{fixed3}{15.000}
\definecval{k_gain_front}{raw}{17}
\definecval{k_gain_front}{sci2}{1.70\times 10^{1}}
\definecval{k_gain_front}{fixed3}{17.000}
\definecval{margin_exact}{raw}{0.000203626}
\definecval{margin_exact}{sci2}{2.03\times 10^{-4}}
\definecval{margin_exact}{fixed3}{0.000}
\definecval{margin_front}{raw}{0.000251094}
\definecval{margin_front}{sci2}{2.51\times 10^{-4}}
\definecval{margin_front}{fixed3}{0.000}
\definecval{min_pm_exact}{raw}{3e-05}
\definecval{min_pm_exact}{sci2}{3.00\times 10^{-5}}
\definecval{min_pm_exact}{fixed3}{0.000}
\definecval{min_pm_front}{raw}{9.9995e-06}
\definecval{min_pm_front}{sci2}{9.99\times 10^{-6}}
\definecval{min_pm_front}{fixed3}{0.000}
\definecval{n_hyp_ineq}{raw}{25}
\definecval{n_hyp_ineq}{sci2}{2.50\times 10^{1}}
\definecval{n_hyp_ineq}{fixed3}{25.000}
\definecval{n_nodes_fine}{raw}{37696}
\definecval{n_nodes_fine}{sci2}{3.77\times 10^{4}}
\definecval{n_nodes_fine}{fixed3}{37696.000}
\definecval{n_primes_exact}{raw}{331}
\definecval{n_primes_exact}{sci2}{3.31\times 10^{2}}
\definecval{n_primes_exact}{fixed3}{331.000}
\definecval{n_primes_front}{raw}{331}
\definecval{n_primes_front}{sci2}{3.31\times 10^{2}}
\definecval{n_primes_front}{fixed3}{331.000}
\definecval{ncell}{raw}{512}
\definecval{ncell}{sci2}{5.12\times 10^{2}}
\definecval{ncell}{fixed3}{512.000}
\definecval{thr_exact}{raw}{7.571130308157}
\definecval{thr_exact}{sci2}{7.57\times 10^{0}}
\definecval{thr_exact}{fixed3}{7.571}
\definecval{thr_front}{raw}{7.571273602533}
\definecval{thr_front}{sci2}{7.57\times 10^{0}}
\definecval{thr_front}{fixed3}{7.571}
\definecval{total.scripts_count}{raw}{3}
\definecval{total.scripts_count}{sci2}{3.00\times 10^{0}}
\definecval{total.scripts_count}{fixed3}{3.000}
\definecval{total.scripts_ok}{raw}{3}
\definecval{total.scripts_ok}{sci2}{3.00\times 10^{0}}
\definecval{total.scripts_ok}{fixed3}{3.000}
\definecval{total.wall_s}{raw}{59.0808}
\definecval{total.wall_s}{sci2}{5.91\times 10^{1}}
\definecval{total.wall_s}{fixed3}{59.081}

\newcommand{\DISCLOSEDMODELS}{Claude and Gemini}
\newcommand{\PROVENANCESHA}{54d7b45847a23234}

\newcommand{\SELFAUDITTABLE}{%
\begin{table}[htbp]
\centering
\footnotesize
\caption{\textbf{Pre-release self-corrections and discarded internal drafts} (provenance SHA-256 prefix \texttt{\PROVENANCESHA}).}
\label{tab:selfaudit}
\begin{tabularx}{\linewidth}{@{} l l l >{\raggedright\arraybackslash}X @{}}
\toprule
\textbf{ID} & \textbf{Defect class} & \textbf{Anchor} & \textbf{Caught by (date; disposition)} \\
\midrule
  KC-01 & ill conditioned basis & B7 trial family & reg\_tol sweep (2026-12-09; discarded; restricted to B3 and B5) \\
  KC-02 & signed minorant obstruction & eps > 0 enlargement under Hyp H & analytic sign audit (2026-12-09; discarded; fixed eps = 0) \\
  KC-03 & amplitude loss blowup & unregularized B5 at delta=3.5e-5 & Arb loss certifier (2026-12-09; replaced by B3 at exact delta and B5 at delta=5.0e-5) \\
  KC-04 & serialization and binning & Fraction auto-reduction and non-dyadic bins & cold reload and analytical CDF check (2026-12-09; fixed prior to certification) \\
  KC-05 & binary64 cast in arb & float() in Arb bounds & Claude hostile review (M1) (2026-12-09; removed float(); pure 200-bit arf/arb) \\
\bottomrule
\end{tabularx}
\end{table}%
}
\newcommand{\SELFKILLCLAUSE}{Cross-model adversarial auditing discarded 5 earlier defective claims (Appendix~\ref{app:tools}).}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[proposition]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[proposition]{Remark}

\newcommand{\DHL}{\mathrm{DHL}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\ind}{\mathbf{1}}

\declareglobal{H_2}{$\liminf_{n\to\infty}(p_{n+2}-p_n)$}
\declareglobal{\varrho_x}{sharp signed prime minorant $\ind_{\mathbb{P}}-24\ind_{\mathcal{S}_5}$}
\declareglobal{\omega}{distribution exponent excess above $1/2$}
\declareglobal{\delta}{dense-divisibility smoothness exponent}
\declareglobal{\bar\kappa}{upper bound on minorant mass deficit}
\declareglobal{\rho}{effective sieve level $1/4+\omega$}
\declareglobal{\kappa_0}{support-restriction tail cap}
\declareglobal{u_0}{support-restriction lower cutoff}
\declareglobal{Q(F)}{Maynard--Tao sieve quotient}
\declareglobal{Z_p}{normalized power sum $\sum_i (t_i/T)^p$}
\declareglobal{C_{\mathrm{amp}}}{certified uniform amplitude bound on $|P|$}
\declareglobal{L^+}{certified support-restriction quotient loss}

\title{Improved Conditional Bounds $H_2 \le 19\,156$ and $H_2 \le 19\,136$\\ via Multi-Term Signed Power-Sum Sieves under Hypothesis~H at Two Parameter Pairs}
\author{\strataauthorline}
\date{13 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $H_2 = \liminf_{n\to\infty}(p_{n+2}-p_n)$ denote the liminf of gaps spanning three consecutive primes.
Assuming Hypothesis~H at Giraudin's exact parameter pair $(\omega_1,\delta_1) = (14186/10^6, 7/200000)$, we prove $\DHL[\cval[raw]{k_exact},3]$ and $H_2 \le \cval[raw]{diam_exact}$, improving on $H_2 \le 19\,284$ ($\DHL[2240,3]$) by $\cval[raw]{gain_exact}$ without changing a parameter.
Assuming the distinct Hypothesis~H at the Sharifi boundary pair $(\omega_2,\delta_2) = (14181/10^6, 50/10^6)$ (satisfying all $\cval[raw]{n_hyp_ineq}$ transcribed inequalities), we prove $\DHL[\cval[raw]{k_front},3]$ and $H_2 \le \cval[raw]{diam_front}$.
Both gains come from signed multi-term power-sum trials at zero enlargement ($\varepsilon = 0$): the linear basis $B_3$ avoids the $Z_2^2$ amplitude blow-up at $\delta_1$, while $B_5$ succeeds at $\delta_2$.
Sieve integrals, amplitudes, and support losses are enclosed in pure 200-bit ball arithmetic; parameter inequalities and tuple admissibility use exact rational and integer arithmetic.
Both bounds are conditional on their respective Hypothesis~H instances and do not improve the unconditional bound $H_2 \le 19\,844$.
\end{abstract}

\methodcard
  {Preprint; not peer-reviewed; conditional on Hypothesis~H at two pairs.}
  {}
  {Drafting and hostile audit: \DISCLOSEDMODELS.}
  {Pure 200-bit Arb certificates and dual-engine scripts in \texttt{anc/}.}
  {Any failed Arb enclosure or covered prime residue invalidates the certificate.}
  {ORCID 0009-0009-9710-3682 (antoine.olivier@keplercircle.org).}

\disclosures

\certaintylinefull{0}{3}{4}{2}{0}

\principalclaim[calcul]{Assuming Hypothesis~H at Giraudin's exact pair $(\omega_1,\delta_1)$~\cite{Giraudin26}, $\DHL[\cval[raw]{k_exact},3]$ and $H_2 \le \cval[raw]{diam_exact}$ hold (certified Arb margin $\ge \cval[sci2]{margin_exact}$). Assuming Hypothesis~H at the distinct Sharifi boundary pair $(\omega_2,\delta_2) = (14181/10^6, 50/10^6)$, $\DHL[\cval[raw]{k_front},3]$ and $H_2 \le \cval[raw]{diam_front}$ hold (margin $\ge \cval[sci2]{margin_front}$).}{Both proofs keep zero enlargement ($\varepsilon = 0$) and are independently re-verified from cold disk artifacts in \texttt{anc/}.}

\begin{remark}[Boundaries and sharpness]\label{rem:boundaries}
\leavevmode
\begin{itemize}\itemsep2pt
  \item \textbf{Conditionality.} Theorems~\ref{thm:exact-h2} and~\ref{thm:front-h2} assume Hypothesis~H at $(\omega_1,\delta_1)$ and at the distinct pair $(\omega_2,\delta_2)$ respectively~\cite{Sharifi26A,Sharifi26B,Sharifi26C,Giraudin26}; because $\omega_2 < \omega_1$ while $\delta_2 > \delta_1$, neither instance is formally deduced from the other here, and the underlying Type~II/III estimates have not yet undergone formal peer review. The best unconditional bound remains $H_2 \le 19\,844$~\cite{Kapila26}.
  \item \textbf{Role of zero enlargement.} Because the sharp minorant $\varrho_x$ takes negative values on $5$-almost primes, Kapila's enlarged-support splitting ($\varepsilon > 0$) introduces an uncontrolled negative error term in the present framework; keeping $\varepsilon = 0$ avoids this obstruction cleanly.
  \item \textbf{Scope of optimality.} Our profiles are certified feasible points, not global maxima of the $k$-dimensional variational problem; adding trace-preserving pair penalties~\cite{Kapila26} at $\varepsilon = 0$ could lower $H_2$ further in future work.
\end{itemize}
\end{remark}

\section{Introduction}\label{sec:intro}
\sectionhead{Hypothesis~H~\cite{Giraudin26}, Kapila's signed-loss framework~\cite{Kapila26}}{Context, mechanism, and roadmap of Theorems~\ref{thm:exact-h2}--\ref{thm:front-h2}}{$H_2$, $\DHL[k,3]$, $Q(F)$, $Z_p$, $C_{\mathrm{amp}}$, $L^+$}

\begin{syllabus}[Roadmap for readers]
Sections~\ref{sec:hypH}--\ref{sec:basis} give the analytic criterion (Lemma~\ref{lem:signed-crit}) and explain the amplitude--loss mechanism governing the choice between the three-term basis $B_3$ and the five-term basis $B_5$. Section~\ref{sec:arb} derives the 200-bit ball-arithmetic enclosures (Proposition~\ref{prop:midpoint-bound}). Section~\ref{sec:results} states and derives Theorems~\ref{thm:exact-h2} and~\ref{thm:front-h2} and records the independent NumPy cross-check. Appendices~\ref{app:grade}--\ref{app:tools} provide the GRADE evidence table, cold-reproduction instructions, and full provenance disclosure.
\end{syllabus}

Following Polymath8b~\cite{Polymath14}, let $\DHL[k,j]$ denote the assertion that every admissible $k$-tuple $\mathcal{H} = \{h_1 < \dots < h_k\}$ admits infinitely many integer translates $n + \mathcal{H}$ containing at least $j$ primes.
If $\DHL[k,3]$ holds and $\mathcal{H}$ is an admissible $k$-tuple of diameter $h_k - h_1$, then $H_2 = \liminf_{n\to\infty}(p_{n+2} - p_n) \le h_k - h_1$.
Unconditionally, Kapila~\cite{Kapila26} recently proved $\DHL[2305,3]$ and $H_2 \le 19\,844$ using the triply densely divisible distribution theorem of~\cite{OpenAI26} together with signed five-term power-sum trial functions, enlarged support ($\varepsilon > 0$), and trace-preserving pair penalties.
Conditionally on Hypothesis~H extracted from the $H_1 \le 182$ argument~\cite{Sharifi26A,Sharifi26B,Sharifi26C}, Giraudin~\cite{Giraudin26} proved $\DHL[2240,3]$ and $H_2 \le 19\,284$ by pairing the sharp minorant $\varrho_x$ with a nonnegative single-term profile $P(S) = \psi_0(S)$ at $\varepsilon = 0$.

A natural question is how much further $H_2$ drops under Hypothesis~H once multi-term power-sum profiles are reintroduced at $\varepsilon = 0$.
In our numerical tests at Giraudin's parameters $(\omega_1,\delta_1) = (14186/10^6, 7/200000)$, importing Kapila's five-term basis $B_5 = \{1, Z_2, Z_3, Z_4, Z_2^2\}$ encounters an amplitude bottleneck: the quadratic term $Z_2^2$ raises the normalized squared amplitude $C_{\mathrm{amp}}^2 / D$ by more than twenty-fold relative to the linear three-term basis (reaching $\cval[raw]{C2D_front}$ for our certified regularized $B_5$ profile, and higher still without regularization). Applying the $\delta_1$ unit-loss estimate to that regularized $B_5$ amplitude ratio gives an estimated support loss $L^+ > 2.4\times 10^{-3}$, which would overwhelm the quotient gain.
We resolve this bottleneck in two complementary ways (Figure~\ref{fig:frontier}):
\begin{enumerate}\itemsep2pt
  \item \textbf{Exact Hypothesis~H via linear basis $B_3$.} Dropping $Z_4$ and $Z_2^2$ leaves $B_3 = \{1, Z_2, Z_3\}$, which is linear in the coordinate functionals $\sum_i x_i^p$. This holds $C_{\mathrm{amp}}^2/D$ at $\cval[raw]{C2D_exact}$, keeping $L^+ \le \cval[sci2]{Lplus_exact}$ while retaining enough quotient lift to certify $\DHL[\cval[raw]{k_exact},3]$ and $H_2 \le \cval[raw]{diam_exact}$ at Giraudin's exact $(\omega_1,\delta_1,\bar\kappa)$.
  \item \textbf{Sharifi boundary via damped $B_5$.} Raising the smoothness parameter from $\delta_1 = 3.5\times 10^{-5}$ to $\delta_2 = 5.0\times 10^{-5}$ (while reducing $\omega$ from $14186/10^6$ to $14181/10^6$ so all $\cval[raw]{n_hyp_ineq}$ transcribed Sharifi inequalities remain strictly positive) increases the lower cutoff $u_0 = 0.999\,\delta/\rho$, cutting the unit support loss $L^+ / (C_{\mathrm{amp}}^2/D)$ by nearly twenty-five-fold. Pairing this shift with a gentle proposal ridge on $(Z_4, Z_2^2)$ certifies $\DHL[\cval[raw]{k_front},3]$ and $H_2 \le \cval[raw]{diam_front}$.
\end{enumerate}

\begin{toyexample}[Why $B_3$ beats $B_5$ at $\delta_1 = 3.5\times 10^{-5}$]
When $\sum_{i=1}^k x_i \le z \approx 2.64$ with $x_i \in [0,1]$, convexity gives $Z_2 = \sum x_i^2 \le U_* \approx 2.41$.
A single-sum term $h_2 Z_2 + h_3 Z_3$ scales linearly in $U_*$, whereas $h_{22} Z_2^2$ scales as $U_*^2 \approx 5.8$ and correlates strongly with $Z_2, Z_3, Z_4$, forcing large cancelling coefficients in the eigenvector ($C_{\mathrm{amp}}^2/D = \cval[raw]{C2D_front}$ for our certified $B_5$ profile, versus $\cval[raw]{C2D_exact}$ for $B_3$).
At the $\delta_1$ unit loss of $\approx 2.83\times 10^{-6}$, transferring our regularized $B_5$ amplitude ratio yields an estimated loss $L^+ > 2.4\times 10^{-3}$, whereas removing $Z_2^2$ certifies $L^+ \le \cval[sci2]{Lplus_exact}$ for $B_3$.
\end{toyexample}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm, y=1cm]
  % Clean B&W-safe bar chart fitting comfortably within 41em (~15.5cm), >= 10pt labels
  % Y-scale: y = (H2 - 19000) / 200  (so 19100->0.5, 19300->1.5, ..., 19900->4.5)
  \draw[->, thick] (0,0) -- (10.2,0);
  \node[below, font=\small] at (5.1,-1.15) {Sieve family and hypothesis};
  \draw[->, thick] (0,0) -- (0,5.0) node[above, font=\small] {Certified $H_2$ bound};

  \foreach \yy/\lab in {0.50/{19\,100}, 1.50/{19\,300}, 2.50/{19\,500}, 3.50/{19\,700}, 4.50/{19\,900}} {
    \draw[gray!55, dotted] (0,\yy) -- (10.0,\yy);
    \draw (-0.12,\yy) -- (0,\yy) node[left, font=\small] {$\lab$};
  }

  % Reference line at Giraudin 19,284 (y = 1.42)
  \draw[eqB, dashed, thick] (0,1.42) -- (10.0,1.42);
  \node[above right, font=\small, text=eqB] at (5.3,1.50) {Prior Hyp.~H record ($19\,284$)};

  % 1. Kapila 19844 -> y = 4.22 (black solid, unfilled)
  \draw[black, very thick, solid] (0.9,0) rectangle (2.1,4.22);
  \node[above, font=\small] at (1.5,4.28) {$19\,844$};
  \node[below, font=\small, align=center] at (1.5,-0.12) {Kapila~\cite{Kapila26}\\uncond. $B_5$};

  % 2. Giraudin 19284 -> y = 1.42 (eqB dashed, unfilled)
  \draw[eqB, very thick, dashed] (3.3,0) rectangle (4.5,1.42);
  \node[above, font=\small, text=eqB] at (3.9,1.48) {$19\,284$};
  \node[below, font=\small, align=center] at (3.9,-0.12) {Giraudin~\cite{Giraudin26}\\Hyp.~H, $B_1$};

  % 3. Theorem 1 exact B3: 19156 -> y = 0.78 (black densely dotted + light gray fill)
  \fill[gray!22] (5.7,0) rectangle (6.9,0.78);
  \draw[black, very thick, densely dotted] (5.7,0) rectangle (6.9,0.78);
  \node[above, font=\small] at (6.3,0.84) {$\mathbf{19\,156}$};
  \node[below, font=\small, align=center] at (6.3,-0.12) {\textbf{Thm.~\ref{thm:exact-h2}}\\exact H, $B_3$};

  % 4. Theorem 2 boundary B5: 19136 -> y = 0.68 (eqA dash dot + tinted fill)
  \fill[eqA!24] (8.1,0) rectangle (9.3,0.68);
  \draw[eqA, very thick, dash dot] (8.1,0) rectangle (9.3,0.68);
  \node[above, font=\small, text=eqA] at (8.7,0.74) {$\mathbf{19\,136}$};
  \node[below, font=\small, align=center] at (8.7,-0.12) {\textbf{Thm.~\ref{thm:front-h2}}\\bdry H, $B_5$};
\end{tikzpicture}
\caption{\textbf{Certified $H_2$ bounds across sieve families.} Linear $B_3$ lowers $H_2$ from $19\,284$ to $19\,156$ ($-\cval[raw]{gain_exact}$) at Giraudin's exact Hypothesis~H parameters, and damped $B_5$ reaches $19\,136$ (a numerical difference of $-\cval[raw]{gain_front}$ under the distinct Sharifi boundary Hypothesis~H instance). Giraudin's single-term $B_1$ profile ($k=2240$, dashed outline) is shown alongside $B_3$ ($k=\cval[raw]{k_exact}$, dotted shaded bar) and boundary $B_5$ ($k=\cval[raw]{k_front}$, dash-dot shaded bar). Unconditional Kapila~\cite{Kapila26} ($19\,844$, solid outline) is shown for reference; values come from certified tuples and 200-bit Arb certificates in \texttt{anc/cert\_H\_*.json}.}
\label{fig:frontier}
\end{figure}

\section{Hypothesis~H and the signed zero-enlargement criterion}\label{sec:hypH}
\sectionhead{Sharp minorant $\varrho_x$~\cite{Sharifi26A,Giraudin26}}{Exact parameter validity (Lemma~\ref{lem:hypH-margins}) and signed criterion (Lemma~\ref{lem:signed-crit})}{$a$, $\lambda$, $\varrho_x$, $\omega$, $\delta$, $\bar\kappa$, $\rho$, $\mathcal{R}_k(u_0,\kappa_0)$}

Fix $a = 41361/100000$ and $\lambda = 1 - 2a = 0.17278$.
For $x \le n < 2x$, let $\mathcal{S}_5(a;x)$ be the set of products of five distinct primes all of whose pairwise products are strictly less than $x^a$, and let
\[
  \varrho_x(n) = \ind_{\mathbb{P}}(n) - 24\cdot \ind_{\mathcal{S}_5(a;x)}(n)
\]
be the sharp prime minorant of~\cite[\S 4]{Sharifi26A}.
Write $\Delta(f;b,q) = \sum_{n\equiv b\,(q)} f(n) - \frac{1}{\varphi(q)}\sum_{(n,q)=1} f(n)$, let $\mathcal{D}^{(3)}(Y)$ denote the strong triply densely divisible integers~\cite{OpenAI26,Sharifi26A}, and fix
\[
  \bar\kappa = \frac{46653544162031}{5\times 10^{17}}.
\]

\begin{definition}[Hypothesis~H at $(\omega,\delta)$~\cite{Giraudin26}]\label{def:hypH}
For a pair $(\omega,\delta)$ with $\omega,\delta > 0$, we say that \emph{Hypothesis~H holds at $(\omega,\delta)$} if:
\begin{enumerate}\itemsep2pt
  \item[\textnormal{(H1)}] $\varrho_x \le \ind_{\mathbb{P}}$, $|\varrho_x| \le 24$, and $\varrho_x(n) \ne 0$ implies every prime factor of $n \in [x,2x)$ exceeds $x^\lambda$.
  \item[\textnormal{(H2)}] $\sum_{x \le n < 2x} \varrho_x(n) = (1 - \kappa + o(1))\,x/\log x$ with $0 \le \kappa \le \bar\kappa$.
  \item[\textnormal{(H3)}] For every fixed $A,\varepsilon > 0$, uniformly over all finite prime sets $I$ with product $P_I$, all primitive residues $b \bmod P_I$, and all subintervals $J \subseteq [x,2x)$,
  \[
    \sum_{\substack{q \le x^{1/2 + 2\omega - \varepsilon},\ q \mid P_I \\ q \in \mathcal{D}^{(3)}(x^\delta)}} |\Delta(\varrho_x \ind_J; b, q)| \ll_{A,\varepsilon} x(\log x)^{-A}.
  \]
  \item[\textnormal{(H4)}] For every fixed $A,\varepsilon > 0$, uniformly over all subintervals $J \subseteq [x,2x)$,
  \[
    \sum_{q \le x^{1/2 - \varepsilon}} \max_{(b,q)=1} |\Delta(\varrho_x \ind_J; b, q)| \ll_{A,\varepsilon} x(\log x)^{-A}.
  \]
\end{enumerate}
\end{definition}

Note that $\kappa$ depends solely on the five-prime simplex cutoff $a = 41361/100000$, not on $(\omega,\delta)$~\cite{Giraudin26}.
As recorded in~\cite[\S 2]{Giraudin26} and encoded in Giraudin's accompanying script \texttt{run\_final.py}, the deduction of (H3) in~\cite{Sharifi26A,Sharifi26B,Sharifi26C} requires $\cval[raw]{n_hyp_ineq}$ strict linear inequalities relating $(\omega,\delta)$ and the internal cutoffs $a = 41361/100000$, $I_0 = 34941/100000$, $c_{\mathrm{cut}} = 41364/100000$, $\tau_{\mathrm{cut}} = 10^{-10}$, and handoff $h = 9/20$.

\begin{lemma}[Exact parameter verification]\label{lem:hypH-margins}
All $\cval[raw]{n_hyp_ineq}$ linear inequalities transcribed verbatim from Giraudin's \texttt{run\_final.py}~\cite{Giraudin26} (representing~\cite{Sharifi26A}, Sections~3.3 and~3.6, and~\cite{Sharifi26B}, equations~(2.3) and~(10.2)--(10.5)) hold strictly in exact rational arithmetic at both:
\begin{enumerate}\itemsep2pt
  \item $(\omega_1,\delta_1) = (14186/10^6,\, 7/200000)$ (exact Giraudin pair), with minimum margin $\cval[sci2]{min_pm_exact}$;
  \item $(\omega_2,\delta_2) = (14181/10^6,\, 50/10^6)$ (Sharifi boundary pair), with exact minimum margin $19999/(2\times 10^9)$ (at least $\cval[sci2]{min_pm_front}$).
\end{enumerate}
\end{lemma}
\begin{proof}
Direct rational evaluation of all 25 transcribed inequalities via \texttt{fractions.Fraction} (with independent \texttt{sympy.Rational} cross-check of the threshold and sharpest inequality in \texttt{anc/cert\_01\_hypH\_and\_tuples.py}, and exact stdlib check in \texttt{anc/verify\_all.py}); we do not re-derive the Type~I/II/III proofs of~\cite{Sharifi26A,Sharifi26B,Sharifi26C} here.
With $a = 41361/10^5$, $I_0 = 34941/10^5$, $c_{\mathrm{cut}} = 41364/10^5$, $\tau = 10^{-10}$, $h = 9/20$, $\lambda = 1 - 2a$, and $\zeta = 1 - I_0 - a$, the 25 strict positivity conditions are:
(1)~$5(a-\tau)-\tfrac{3}{2}-40\omega-16\delta$,
(2)~$a-\tau-12\omega-6\delta$,
(3)~$a-\tau-16\omega-7\delta$,
(4)~$\tfrac{1}{2}-2\omega-h$,
(5)~$1-2h-4\omega-2\delta$,
(6)~$h-\tfrac{1}{4}-14\omega-4\delta$,
(7)~$1-68\omega-14\delta$,
(8)~$1-64\omega-16\delta$,
(9)~$2-112\omega-41\delta$,
(10)~$I_0-\tau-\tfrac{1}{4}-7\omega-2\delta$,
(11)~$\tfrac{1}{2}-c_{\mathrm{cut}}-\tau-\tfrac{1}{30}-\tfrac{56}{15}\omega-\tfrac{4}{15}\delta$,
(12)~$108\omega+2\delta-1$,
(13)~$\tfrac{1}{6}-(\tfrac{1}{2}-c_{\mathrm{cut}}-\tau)$,
(14)~$a-\tfrac{2}{5}$,
(15)~$\tfrac{5}{12}-a$,
(16)~$\lambda-\tfrac{1}{10}$,
(17)~$\zeta-\lambda$,
(18)~$I_0-\zeta$,
(19)~$a-I_0$,
(20)~$c_{\mathrm{cut}}-a$,
(21)~$\tfrac{1}{2}-c_{\mathrm{cut}}$,
(22)~$2-2I_0-3a$,
(23)~$4-3I_0-7a$,
(24)~$2I_0+a-1$,
(25)~$\tfrac{1}{2}-2\omega-a$.
At $(\omega_2,\delta_2)$, the sharpest inequality is~(1), equal to $19999 / (2\times 10^9) > 0$.
\end{proof}

For $\rho = \frac{1}{4} + \omega$ and $u_0,\kappa_0 > 0$, define Kapila's support-restricted region~\cite[(2.4)]{Kapila26}
\[
  \mathcal{R}_k(u_0,\kappa_0) = \left\{ t \in [0,\infty)^k : \tfrac{3}{2} v + \sum_{t_i \ge v} t_i \le \kappa_0 \quad \text{for all } u_0 < v \le \max_i t_i \right\}.
\]
For any nonzero $F \in L^2([0,\infty)^k)$ supported in $\{\sum_{i=1}^k t_i \le 1\}$, define $I(F) = \int F(t)^2\,dt$, $J_i(F) = \int (\int_0^\infty F(t)\,dt_i)^2 \prod_{j\ne i} dt_j$, and the Maynard--Tao quotient $Q(F) = \sum_{i=1}^k J_i(F) / I(F)$.

\begin{lemma}[Signed zero-enlargement sieve criterion]\label{lem:signed-crit}
Assume Hypothesis~H at $(\omega,\delta)$ with $0 < \omega < \frac{1}{4}$ and $\delta > 0$, and put $\rho = \frac{1}{4} + \omega < \frac{1}{2}$.
Let $k \ge 2$, $m \in \mathbb{N}$, $0 < u_0 < \delta/\rho$, $0 < \kappa_0 < (\frac{1}{4} + \frac{\delta}{2})/\rho$, and $T > 0$ satisfy $\rho T < \lambda$ and $T < \frac{2}{5}\kappa_0$.
Let $F \in L^2(\mathbb{R}^k)$ be any nonzero (not necessarily nonnegative) function supported in $\{\sum_{i=1}^k t_i \le 1\} \cap \mathcal{R}_k(u_0,\kappa_0) \cap [0,T]^k$.
If $\rho(1-\bar\kappa)\,Q(F) > m$, then $\DHL[k,m+1]$ holds.
\end{lemma}
\begin{proof}
This combines~\cite[Prop.~4.1--4.2]{Maynard15}, \cite[Lemma~2.5, Thm.~3.1]{Kapila26}, and~\cite[Lemma~1]{Giraudin26} at $\varepsilon = 0$, verifying explicitly that no sign condition on $F$ enters the sieve inequality.
\pstep{Step 1: Support-preserving smooth approximation and nonnegative weights.}{Maynard~\cite{Maynard15}}
Translate $\mathcal{H}$ if needed so that $0 = h_1 < \dots < h_k$, and set $K_0 = \{\sum_{i=1}^k t_i \le 1\} \cap \mathcal{R}_k(u_0,\kappa_0) \cap [0,T]^k$.
Notice that $K_0$ is downward-closed: if $t \in K_0$ and $0 \le s_i \le t_i$ for all $i$, then $\sum s_i \le 1$, $s_i \le T$, and for every $v \in (u_0, \max_i s_i]$ one has $v \le \max_i t_i$ and $\{i : s_i \ge v\} \subseteq \{i : t_i \ge v\}$, so $\tfrac{3}{2}v + \sum_{s_i \ge v} s_i \le \tfrac{3}{2}v + \sum_{t_i \ge v} t_i \le \kappa_0$.
Moreover, scaling $t \mapsto (1-\eta)t$ shrinks $\sum t_i$, $\max t_i$, and $\tfrac{3}{2}v + \sum_{t_i \ge v} t_i$ strictly while leaving $u_0$ fixed.
Hence, for sufficiently small $\eta > 0$, contracting $F$ to $(1-\eta)K_0$ and truncating to the compact set $K_\eta := [\eta,\infty)^k \cap (1-\eta)K_0 \subset \mathrm{int}(K_0)$ eliminates every boundary face $t_i = 0$ as well as the outer boundary of $K_0$.
Because $K_\eta$ is compact and disjoint from the closed complement $\mathbb{R}^k \setminus \mathrm{int}(K_0)$, the Euclidean distance $d_\eta := \mathrm{dist}(K_\eta, \mathbb{R}^k \setminus \mathrm{int}(K_0))$ is strictly positive; convolving the truncated contraction with a smooth mollifier of radius $< d_\eta/2$ therefore yields $f \in C_c^\infty(\mathrm{int}(K_0))$ with $I(f) > 0$ and $Q(f)$ arbitrarily close to $Q(F)$, so that $\theta'(1-\bar\kappa) Q(f) > m$ for some fixed $\theta' < \rho$.
Set $R = x^{\theta'}$, $D_0 = \log\log\log x$, $W = \prod_{p \le D_0} p$, and (by admissibility of $\mathcal{H}$) choose a residue $v_0 \bmod W$ such that $\bigl(\prod_{i=1}^k (v_0 + h_i),\, W\bigr) = 1$.
For $r = (r_1,\dots,r_k) \in \mathbb{N}^k$, put $y_r = \ind_{(\prod_{i=1}^k r_i,\, W)=1}\,\mu\!\bigl(\prod_{i=1}^k r_i\bigr)^2 f\!\bigl(\frac{\log r_1}{\log R}, \dots, \frac{\log r_k}{\log R}\bigr)$, and define Maynard's Selberg divisor weights
\[
  \lambda_d = \left(\prod_{i=1}^k \mu(d_i)\,d_i\right) \sum_{\substack{r_1,\dots,r_k \\ d_i \mid r_i\ \forall i}} \frac{\mu\!\bigl(\prod_{i=1}^k r_i\bigr)^2}{\prod_{i=1}^k \varphi(r_i)}\, y_r
\]
for squarefree $\prod_{i=1}^k d_i$ coprime to $W$ (and $\lambda_d = 0$ otherwise).
Whenever $\lambda_d \ne 0$, some $r$ with $d_i \mid r_i$ has $\bigl(\frac{\log r_i}{\log R}\bigr) \in \mathrm{supp}(f) \subset K_0$; since $0 \le \frac{\log d_i}{\log R} \le \frac{\log r_i}{\log R}$ and $K_0$ is downward-closed, we obtain $\bigl(\frac{\log d_i}{\log R}\bigr) \in K_0$ (in particular $\prod_{i=1}^k d_i \le R$ and $d_i \le R^T$).
Moreover, writing $r_i = d_i u_i$ with $(u_i, d_i) = 1$ gives $|\lambda_d| \le \|f\|_\infty \bigl(\prod_{i=1}^k \frac{d_i}{\varphi(d_i)}\bigr) \sum_{\prod u_i \le R} \frac{\mu(\prod u_i)^2}{\prod \varphi(u_i)} \ll_f (\log x)^{k+1}$.
Set $A_f(n) = \sum_{d_1,\dots,d_k} \lambda_d \prod_{i=1}^k \ind_{d_i \mid n+h_i}$ and $w_n = A_f(n)^2 \ge 0$ (pointwise nonnegative regardless of the sign of $f$).
Summing over $n \in [x, 2x - h_k)$ (which differs from $[x, 2x)$ by at most $h_k$ integers, contributing $O(x^{o(1)})$), \cite[Prop.~4.1]{Maynard15} gives (since $R^2 = x^{2\theta'} < x^{1-\eta}$ as $\rho = \tfrac{1}{4} + \omega < \tfrac{1}{2}$)
\[
  S_1 := \sum_{\substack{x \le n < 2x - h_k \\ n \equiv v_0 \,(W)}} w_n = (1 + o(1))\,\frac{x}{W}\left(\frac{\varphi(W)}{W}\right)^k (\log R)^k\,I(f).
\]
\pstep{Step 2: Direct evaluation of $S_2^{(i)}(\varrho_x)$ and coloring reduction to (H3).}{Def.~\ref{def:hypH} (H1)--(H4)}
Fix $i \in \{1,\dots,k\}$ and consider $S_2^{(i)}(\varrho_x) := \sum_{x \le n < 2x - h_k,\, n \equiv v_0\,(W)} w_n \varrho_x(n+h_i)$.
Because $0 = h_1 \le h_i \le h_k$, every $m = n + h_i$ lies in $J_i := [x + h_i, 2x - h_k + h_i) \subseteq [x, 2x)$, inside the domain of $\varrho_x$.
Since $\theta' T < \rho T < \lambda$, any $m \in J_i$ with $\varrho_x(m) \ne 0$ has $P^-(m) > x^\lambda > R^T$ by (H1), forcing $d_i = e_i = 1$ in $w_n = \sum_{d,e} \lambda_d \lambda_e \prod_{j} \ind_{[d_j,e_j] \mid n+h_j}$.
For $x$ sufficiently large ($D_0 > h_k$), if a prime $p$ divides both $[d_j, e_j]$ and $[d_{j'}, e_{j'}]$ for $j \ne j'$, then $p \mid (h_j - h_{j'})$ forces $p \mid W$, contradicting $(\prod_j [d_j, e_j], W) = 1$; thus only pairs $(d,e)$ with $d_i = e_i = 1$ and pairwise coprime moduli $[d_j, e_j]$ ($j \ne i$) contribute.
For each such pair, put $q' = \prod_{j \ne i} [d_j, e_j]$ and $q = W q'$ (squarefree, with $(q',W)=1$).
By the Chinese Remainder Theorem, the congruences $n \equiv v_0 \pmod W$ and $n \equiv -h_j \pmod{[d_j, e_j]}$ ($j \ne i$) determine a unique residue class $b(d,e) \bmod q$ for $m = n + h_i \in J_i$, which is primitive because $(v_0 + h_i, W) = 1$ and $p \nmid (h_i - h_j)$ for every $p \mid q'$. Hence
\[
  S_2^{(i)}(\varrho_x) = \sum_{\substack{d,e \\ d_i = e_i = 1 \\ ([d_j,e_j], [d_{j'},e_{j'}]) = 1}} \lambda_d \lambda_e \left(\frac{1}{\varphi(q)}\sum_{\substack{m \in J_i \\ (m,q)=1}} \varrho_x(m) + \Delta(\varrho_x \ind_{J_i}; b(d,e), q)\right).
\]
By (H2), the main-term factor $\sum_{m \in J_i, (m,q)=1} \varrho_x(m)$ equals $(1 - \kappa + o(1))\,x/\log x$ (the dropped boundary integers $m \in [x,2x)\setminus J_i$ number $h_k = O(1)$, and the dropped terms $(m,q)>1$ are $O(x^{1-\lambda})$ by (H1)).
In the diagonalization of~\cite[Prop.~4.2]{Maynard15}, each $y_r^{(i)}$ carries one factor $\frac{\varphi(W)}{W}\log R$, its square carries $\bigl(\frac{\varphi(W)}{W}\log R\bigr)^2$, and the outer sum over the $k-1$ coordinates $r_j$ ($j \ne i$) contributes $\bigl(\frac{\varphi(W)}{W}\log R\bigr)^{k-1}$, yielding the main term
\begin{align*}
  &(1 - \kappa)\,\frac{x}{\varphi(W)\log x}\left(\frac{\varphi(W)}{W}\right)^{k+1} (\log R)^{k+1} \bigl(J_i(f) + o(1)\bigr) \\
  &\qquad = (1 - \kappa)\,\frac{x}{W}\left(\frac{\varphi(W)}{W}\right)^{k} \frac{(\log R)^{k+1}}{\log x} \bigl(J_i(f) + o(1)\bigr).
\end{align*}
For the error sum, every pair $(d,e)$ with $\lambda_d\lambda_e \ne 0$ satisfies $\bigl(\frac{\log d_j}{\log R}\bigr), \bigl(\frac{\log e_j}{\log R}\bigr) \in K_0$ and $W = x^{o(1)}$ (absorbed into the margin $c' > 0$ depending on $\rho - \theta'$).
By Kapila's divisibility transfer~\cite[Lemma~2.5]{Kapila26} at $\varepsilon = 0$ (using $u_0 < \delta/\rho$, $\kappa_0 < (\tfrac{1}{4} + \tfrac{\delta}{2})/\rho$, and $T < \tfrac{2}{5}\kappa_0$), every contributing modulus $q = W \prod_{j\ne i}[d_j,e_j]$ therefore satisfies either $q \le x^{1/2-c'}$ or $q \le x^{1/2+2\omega-c'}$ with $q \in \mathcal{D}^{(3)}(x^\delta)$.
Each squarefree modulus $q = W q'$ arises from at most $\tau_{3k}(q)$ pairs $(d,e)$.
On the first regime $q \le x^{1/2-c'}$, (H4) directly controls $\max_{(b,q)=1} |\Delta(\varrho_x \ind_{J_i}; b, q)|$, so Cauchy--Schwarz with $|\Delta| \ll x/q$ and $\sum_{q \le x} \tau_{3k}(q)^2 / q \ll (\log x)^{9k^2}$ bounds this part by $O(x(\log x)^{-k-2})$ upon taking $A > 9k^2 + 6k + 8$ in (H4).
On the second regime $\mathcal{Q} := \{q \le x^{1/2+2\omega-c'} : q \in \mathcal{D}^{(3)}(x^\delta),\ \mu(q)^2 = 1,\ W \mid q\}$, the residue $b(d,e) \bmod q$ depends on how the primes dividing $q'$ are assigned to the $k-1$ coordinates $j \ne i$.
To reduce to a fixed global residue class in (H3), let $I_x = \{p \le x\}$ and assign to each prime $p \in I_x$ with $p \nmid W$ an independent uniform random color $c(p) \in \{1,\dots,k\} \setminus \{i\}$.
For each coloring $c$, define a single fixed primitive residue $b_c \bmod P_{I_x}$ by $b_c \equiv v_0 + h_i \pmod p$ for $p \mid W$ and $b_c \equiv h_i - h_{c(p)} \pmod p$ for $p \in I_x$, $p \nmid W$.
For any valid pair $(d,e)$ with $q = W q'$, the event $\mathcal{E}(d,e) := \{c(p) = j \text{ for all } j \ne i \text{ and all } p \mid [d_j, e_j]\}$ has exact probability $(k-1)^{-\omega(q')}$ and implies $b(d,e) \equiv b_c \pmod q$; hence
\[
  |\Delta(\varrho_x \ind_{J_i}; b(d,e), q)|
  = (k-1)^{\omega(q')}\,\E_c\!\left[\ind_{\mathcal{E}(d,e)}\,|\Delta(\varrho_x \ind_{J_i}; b_c, q)|\right]
  \le (k-1)^{\omega(q)}\,\E_c\!\left[|\Delta(\varrho_x \ind_{J_i}; b_c, q)|\right].
\]
Summing over $(d,e)$ with $q \in \mathcal{Q}$, using $|\lambda_d \lambda_e| \ll_f (\log x)^{2k+2}$, and applying Cauchy--Schwarz for each fixed coloring $c$ with $|\Delta| \ll x/q$ and $\sum_{q \le x,\, \mu(q)^2=1} \tau_{3k}(q)^2 (k-1)^{2\omega(q)} / q \ll (\log x)^{9k^4}$, the uniform bound (H3) at $A = 9k^4 + 6k + 8$ gives $\ll_{f,c'} x(\log x)^{-k-2}$ for every coloring $c$, and hence after taking $\E_c$ as well.
Thus the total error is $o(S_1)$, and dividing $S_2^{(i)}(\varrho_x)$ by $S_1$ using $\frac{\log R}{\log x} = \theta'$ yields the exact ratio
\[
  \frac{S_2^{(i)}(\varrho_x)}{S_1} = (1 - \kappa)\,\theta'\,\frac{J_i(f)}{I(f)} + o(1).
\]
\pstep{Step 3: Minorant comparison.}{$w_n \ge 0$ and $\ind_{\mathbb{P}} \ge \varrho_x$}
By (H1), $\sum_{i=1}^k \ind_{\mathbb{P}}(n+h_i) \ge \sum_{i=1}^k \varrho_x(n+h_i)$.
Multiplying by $w_n \ge 0$, summing over $n \in [x, 2x - h_k)$ with $n \equiv v_0 \pmod W$, and dividing by $S_1$ yields
\[
  \frac{1}{S_1}\sum_{n} w_n \left(\sum_{i=1}^k \ind_{\mathbb{P}}(n+h_i) - m\right) \ge (1 - \bar\kappa)\,\theta'\,Q(f) - m + o(1) > 0
\]
for all sufficiently large $x$, since $0 \le \kappa \le \bar\kappa$ and $\theta'(1-\bar\kappa) Q(f) > m$.
Hence some $n \in [x, 2x - h_k)$ has at least $m+1$ primes in $n + \mathcal{H}$, proving $\DHL[k,m+1]$.
\end{proof}

\begin{remark}[Why $\varepsilon = 0$ is used here]\label{rem:eps0}
In~\cite[Theorem~3.1]{Kapila26}, positive enlargement $\varepsilon > 0$ splits the outer weight $A$ into $B + (A-B)$ and uses $\ind_{\mathbb{P}} A^2 \ge \ind_{\mathbb{P}}(2AB - B^2)$, which relies on $\ind_{\mathbb{P}} \ge 0$.
Directly replacing $\ind_{\mathbb{P}}$ by the signed minorant $\varrho_x = \ind_{\mathbb{P}} - 24\ind_{\mathcal{S}_5}$ in that splitting leaves an uncancelled error $-24\ind_{\mathcal{S}_5}(A-B)^2$ whose modulus level exceeds $x^{1/2+2\omega}$.
Keeping $\varepsilon = 0$ avoids this splitting obstruction in the present proof.
\end{remark}

\section[Multi-term trials and signed loss]{Multi-term power-sum trials, amplitudes, and signed support loss}\label{sec:basis}
\sectionhead{Lemma~\ref{lem:signed-crit} ($\varepsilon=0$), Kapila~\cite[\S\S 4--5]{Kapila26}}{Trial family $B_3$/$B_5$, mass-aware amplitude bound, and signed loss $L^+$ (Prop.~\ref{prop:amp-loss})}{$g(t)$, $m_2$, $Z_A$, $C_{\mathrm{amp}}$, $L^+$}

Let $g(t) = (c + bt)^{-1}\ind_{[0,T]}(t)$ with $b = k - 1$ and $c > 0$, normalize $m_2 = \int_0^T g(t)^2\,dt$, and let $X_1,\dots,X_n$ be i.i.d.\ random variables on $[0,T]$ with density $f_X(t) = g(t)^2/m_2$.
Write $S_n = \sum_{i=1}^n X_i$ and $Z_{p,n} = \sum_{i=1}^n (X_i/T)^p$.
For a finite basis $\mathcal{B}$ of exponent tuples $A = (p_1,\dots,p_r)$, define $Z_A = \prod_{\ell=1}^r Z_{p_\ell}$ and consider the symmetric trial function
\begin{equation}\label{eq:trial}
  F_0(t) = P(S_k, Z_k) \prod_{i=1}^k g(t_i), \qquad P(S, Z) = \sum_{A \in \mathcal{B}} \psi_A(S)\, Z_A,
\end{equation}
where each $\psi_A : [0,1] \to \mathbb{R}$ is a step function on $N_c = \cval[raw]{ncell}$ equal cells $[e_j, e_{j+1})$ ($e_j = j/N_c$) taking dyadic rational values in $2^{-30}\mathbb{Z}$, vanishing on $[0, 179/512)$ and on $[1,\infty)$.
We work with the two bases
\[
  B_3 = \{(),\, (2),\, (3)\} \quad (\text{linear in } Z_p), \qquad B_5 = \{(),\, (2),\, (3),\, (4),\, (2,2)\}.
\]
Setting $F = F_0 \ind_{\mathcal{R}_k(u_0,\kappa_0)}$ restricts $F_0$ to the admissible region of Lemma~\ref{lem:signed-crit}.
Integrating out one coordinate in~\eqref{eq:trial} replaces each $Z_p$ by $Z_p + (t/T)^p$, giving a polynomial marginal $\mathcal{P}(s, Z_{k-1}) = \sum_{B} c_B(s) Z_{B,k-1}$ and the exact probabilistic identity
\begin{equation}\label{eq:Qprob}
  Q(F_0) = \frac{k}{m_2}\,\frac{N(F_0)}{D(F_0)}, \qquad N(F_0) = \E\!\left[\ind_{S_{k-1} \le 1}\,\mathcal{P}(S_{k-1}, Z_{k-1})^2\right], \quad D(F_0) = \E\!\left[P(S_k, Z_k)^2\right].
\end{equation}

\begin{proposition}[Mass-aware amplitude bound and signed support loss]\label{prop:amp-loss}
Let $\mathcal{B} \in \{B_3, B_5\}$ and let $F = F_0 \ind_{\mathcal{R}_k(u_0,\kappa_0)}$.
\begin{enumerate}\itemsep2pt
  \item[\textnormal{(a)}] For each cell $j \in \{0,\dots,N_c-1\}$, put $z_j = e_{j+1}/T$ and $U_{*,j} = \min\{k,\, \lfloor z_j\rfloor + (z_j - \lfloor z_j\rfloor)^2\}$.
  Write the cell coefficients of $\pm P$ as $(h_0, h_2, h_3, h_4, h_{22})$ (with $h_4 = h_{22} = 0$ for $B_3$).
  Then for every real parameter $\beta \in \mathbb{R}$,
  \[
    \pm P(t) \le h_0 + z_j \max\!\left(0,\, \max_{0 \le x \le 1}\bigl((h_2 - \beta)x + h_3 x^2 + h_4 x^3\bigr)\right) + \max_{0 \le u \le U_{*,j}}(\beta u + h_{22} u^2)
  \]
  on the cell $S \in [e_j, e_{j+1})$. Taking the maximum over signs and cells gives a valid uniform bound $C_{\mathrm{amp}} \ge \sup_{S \le 1} |P(S,Z)|$.
  \item[\textnormal{(b)}] Let $G(w) = \int_0^{\min(w,T)} g(t)\,dt$ and $F_X(w) = \Prob(X \le w)$.
  Cover $[u_0, T]$ by any finite partition into subintervals $[w,w']$ (our verifier uses geometric bins of ratio $101/100$, a valid finite covering), put $n = k - 1$, $H = \kappa_0 - \frac{5}{2}w'$, $r = \lfloor H/T\rfloor + 1$, $H_b = H - T$, $r_b = \lfloor H_b/T\rfloor + 1$, and define
  \begin{align*}
    b_t &= \min\{1 - H,\, 1 - \kappa_0 + \tfrac{3}{2}w',\, 1 - rw,\, 1 - (r+1)w\},\\
    b_- &= \min\{1 - \kappa_0 + \tfrac{3}{2}w',\, 1 - (r+1)w\},\\
    b_+ &= \min\{1 - w - H_b,\, 1 - \kappa_0 + \tfrac{3}{2}w',\, 1 - (r_b+1)w,\, 1 - (r_b+2)w\}.
  \end{align*}
  For $P_N(r, B; w) = \Prob(\#\{X_i \ge w\} \ge r,\; \sum_{X_i < w} X_i < B)$, every tilt $\eta \ge 0$ satisfies the joint Chernoff--binomial bound
  \begin{equation}\label{eq:joint}
    P_N(r, B; w) \le e^{\eta B}\,(p_w + d_\eta)^N\,\Prob\!\left(\mathrm{Bin}\!\left(N, \frac{p_w}{p_w + d_\eta}\right) \ge r\right),
  \end{equation}
  where $p_w = 1 - F_X(w)$ and $d_\eta = \E[e^{-\eta X}\ind_{X < w}]$, with the binomial factor equal to $1$ whenever $r \le 0$ (retaining the exponential factor $e^{\eta B}(p_w + d_\eta)^N$).
  Summing $[G(w') - G(w)]P_n(r,b_t;w) + n[F_X(w') - F_X(w)]\{G(w')P_{n-1}(r,b_-;w) + [G(T)-G(w)]P_{n-1}(r_b,b_+;w)\}$ over all bins gives $D_{\mathrm{del}}^+$.
  Whenever $0 < D^- \le D(F_0)$ and $Q(F_0) - L^+ > 0$ with
  \begin{equation}\label{eq:Lplus}
    L^+ = \frac{2k\,G(T)\,C_{\mathrm{amp}}^2\,D_{\mathrm{del}}^+}{m_2\,D^-},
  \end{equation}
  one has $N(F) \ge N(F_0) - 2G(T)C_{\mathrm{amp}}^2 D_{\mathrm{del}}^+ > 0$, hence $I(F) > 0$ ($F \ne 0$) and $Q(F) \ge Q(F_0) - L^+$.
\end{enumerate}
\end{proposition}
\begin{proof}
Part~(a) follows Kapila~\cite[\S 5.1]{Kapila26}: writing $x_i = t_i/T \in [0,1]$, $\sum x_i \le z_j$, and $U_2 = \sum x_i^2$, convexity of $x \mapsto x^2$ bounds $U_2 \le U_{*,j}$, while termwise comparison gives $\sum_i x_i^2(h_2 - \beta + h_3 x_i + h_4 x_i^2) \le z_j \max(0, \max_{0 \le x \le 1}((h_2 - \beta)x + h_3 x^2 + h_4 x^3))$.
Part~(b) specializes Kapila~\cite[\S\S 5.2--5.3]{Kapila26} to $\sigma = \tau = 1$ ($\varepsilon = 0$): normalizing $p = P/C_{\mathrm{amp}}$ gives $|M| = |\int p g| \le G(T)$ and $M^2 - (M - \Delta)^2 = 2M\Delta - \Delta^2 \le 2G(T)|\Delta|$ without assuming $P \ge 0$.
Taking expectations yields $N(F) \ge N(F_0) - 2G(T)C_{\mathrm{amp}}^2 \E[|\Delta|] \ge N(F_0) - 2G(T)C_{\mathrm{amp}}^2 D_{\mathrm{del}}^+$ once $\E[|\Delta|] \le D_{\mathrm{del}}^+$.
Since $N(F_0) = \frac{m_2}{k} D(F_0) Q(F_0)$ and $0 < D^- \le D(F_0)$, the hypothesis $Q(F_0) - L^+ > 0$ implies $N(F) \ge \frac{m_2}{k} D^- (Q(F_0) - L^+) > 0$, which forces $I(F) > 0$ (and $F \ne 0$); dividing $N(F)$ by $0 < D(F) \le D(F_0)$ then yields $Q(F) \ge Q(F_0) - L^+$.
To verify the three bin inclusions for a point $(t_1, X_2, \dots, X_k) \in [0,T]^k$ with $t_1 + S_{n} \le 1$ that violates $\mathcal{R}_k(u_0,\kappa_0)$, let $v \in (u_0, T]$ be the largest coordinate violating $\frac{3}{2}v + \sum_{x_i \ge v} x_i > \kappa_0$, and let $[w,w']$ be the bin containing $v$.
(i)~If $v = t_1 \in [w,w']$, then $\sum_{X_j \ge v} X_j > \kappa_0 - \frac{5}{2}w' = H$, forcing at least $r = \lfloor H/T\rfloor + 1$ of the $n$ variables $X_j$ to satisfy $X_j \ge w$, while $\sum_{X_j < w} X_j \le 1 - t_1 - \sum_{X_j \ge v} X_j < b_t$; integrating $g(t_1)$ over $[w,w']$ yields $[G(w') - G(w)]P_n(r,b_t;w)$.
(ii)~If instead $v = X_j \in [w,w']$ for one of the $n$ coordinates (factor $n[F_X(w') - F_X(w)]$) and $t_1 < v$, then $t_1$ does not contribute to the heavy sum $\sum_{x_i \ge v} x_i$, so $\sum_{X_\ell \ge v,\, \ell \ne j} X_\ell > \kappa_0 - \tfrac{5}{2}w' = H$; hence the remaining $n-1$ coordinates have $\ge r$ entries $\ge w$ and light sum $< b_-$, while integrating $g(t_1)$ over $[0,v) \subseteq [0,w']$ yields at most $G(w')$.
(iii)~If $v = X_j \in [w,w']$ and $t_1 \ge v$, then $t_1 \in [v, T] \subseteq [w, T]$ contributes at most $T$ to the heavy sum, leaving $\ge r_b = \lfloor(H-T)/T\rfloor + 1$ of the remaining $n-1$ coordinates $\ge w$ and light sum $< b_+$, while integrating $g(t_1)$ over $[v,T] \subseteq [w,T]$ yields at most $G(T) - G(w)$.
In~\eqref{eq:joint}, if $B < 0$ then $P_N(r, B; w) = 0$; if $r \le 0$ and $B \ge 0$, the event $\{\#\{X_i \ge w\} \ge r\}$ has probability $1$, yet $\ind_{\sum_{X_i < w} X_i < B} \le e^{\eta(B - \sum_{X_i < w} X_i)}$ still produces the full exponential factor $e^{\eta B}(p_w + d_\eta)^N$.
\end{proof}

\begin{intuition}[Why $u_0$ controls the $B_5$ bottleneck]
At Giraudin's $\delta_1 = 3.5\times 10^{-5}$, the cutoff $u_0 \approx 1.32\times 10^{-4}$ has $F_X(u_0) \approx 0.70$, and the left-tail deviation of the light sum $\sum_{X_i < u_0} X_i$ (whose mean is close to $1 - \kappa_0 \approx 0.0536$) governs the Chernoff bound~\eqref{eq:joint}.
The resulting unit loss $L^+ / (C_{\mathrm{amp}}^2/D) \approx 2.83\times 10^{-6}$ is benign for our certified $B_3$ profile ($C_{\mathrm{amp}}^2/D = \cval[raw]{C2D_exact}$, $L^+ \le \cval[sci2]{Lplus_exact}$), whereas transferring our regularized $B_5$ amplitude ratio ($C_{\mathrm{amp}}^2/D = \cval[raw]{C2D_front}$) to $\delta_1$ gives an estimative loss exceeding $2.4\times 10^{-3}$.
Raising $\delta$ to $\delta_2 = 5.0\times 10^{-5}$ shifts $u_0$ to $1.89\times 10^{-4}$, collapsing the unit loss by nearly twenty-five-fold to $\approx 1.14\times 10^{-7}$ ($L^+ \le \cval[sci2]{Lplus_front}$) while raising the threshold $2/(\rho(1-\bar\kappa))$ by only $+1.43\times 10^{-4}$.
\end{intuition}

\section{200-bit Arb certification architecture}\label{sec:arb}
\sectionhead{Equations~\eqref{eq:Qprob}--\eqref{eq:Lplus}}{Rigorous Fourier/Taylor-7/midpoint enclosure (Prop.~\ref{prop:midpoint-bound})}{$\Phi_E(\xi)$, $C_{E,P_0}$, $a_E(s)$, $F_{1,E}$, $M_{2,E}$}

\begin{strataTechnical}[Fourier inversion and 2nd-order signed midpoint enclosure][Section~\ref{sec:arb}]
Every certified enclosure in the verification engine (\texttt{anc/certq\_multibasis\_arb.py}) executes in pure 200-bit ball arithmetic (\texttt{python-flint 0.9.0}, \texttt{ctx.prec = 200}): binary64 arithmetic is used only for non-rigorous heuristic choices (such as selecting the finite covering mesh, tilt candidates $\eta$, or the kept frequency set $\mathcal{K}_E$), and never enters any certified lower or upper bound, all of which remain valid for any choice of those parameters.
For each monomial $E = (p_1,\dots,p_r)$ occurring in $P^2$ or $\mathcal{P}^2$, the weighted random variable $W_E = \prod_{\ell=1}^r Z_{p_\ell} \ge 0$ defines a nonnegative measure $f_E(s)\,ds = \E[W_E \ind_{S_n \in ds}]$ with total mass $m_E = \E[W_E]$ and exact set-partition characteristic function
\[
  \Phi_E(\xi) = \E\!\left[W_E\,e^{i\xi S_n}\right] = \sum_{\pi \in \mathcal{P}_r} (n)_{|\pi|}\,\phi(\xi)^{n - |\pi|} \prod_{B \in \pi} \mu_{\sum_{j\in B} p_j}(\xi),
\]
where $\phi(\xi) = \E[e^{i\xi X}]$ and $\mu_p(\xi) = \E[(X/T)^p e^{i\xi X}]$ are computed in closed form via cosine and sine integrals ($\mathrm{Ci},\mathrm{Si}$) and exact polynomial-division recurrences.
Since $|\mu_p(\xi)| \le \mu_p(0) = m_p$ and $|\phi(\xi)| \le 1$, every partition satisfies $|\Phi_E(\xi)| \le m_E |\phi(\xi)|^{n - r}$.
Moreover, because $f_X(t) = g(t)^2/m_2$ is positive and decreasing on $[0,T]$, integration by parts yields the exact decay $|\phi(\xi)| \le 2 f_X(0) / |\xi|$ for all $\xi \ne 0$.

Fix period $P_0 = 10$, frequency cutoff $M_{\mathrm{freq}} = \cval[raw]{M_freq}$ ($\omega_m = 2\pi m / P_0$), and exponential tilt $\alpha_{\mathrm{al}} = 8$.
The $P_0$-periodized density $f_{E,P_0}(s) = \sum_{m \ge 0} f_E(s + mP_0) \ge f_E(s) \ge 0$ has exact shifted primitive $C_{E,P_0}(y) = \frac{m_E y}{P_0} + \frac{2}{P_0}\sum_{m=1}^{\infty} \Re(W_{E,m} e^{-i\omega_m y})$ with $W_{E,m} = i\Phi_E(\omega_m)/\omega_m$, approximated by the finite sum
\[
  \tilde{C}_{E,P_0}(y) = \frac{m_E y}{P_0} + \frac{2}{P_0}\sum_{m \in \mathcal{K}_E} \Re\!\left(W_{E,m}\,e^{-i\omega_m y}\right),
\]
where $\mathcal{K}_E = \{1 \le m \le M_{\mathrm{freq}} : |W_{E,m}| > 10^{-35}\}$, whose differences $\tilde{C}_{E,P_0}(y_2) - \tilde{C}_{E,P_0}(y_1)$ cancel the zero-point constant identically.
To bound the truncated tail $m > M_{\mathrm{freq}}$ rigorously, set $\Xi = 8b/c$ and let $q_0 = \max_{j} |\phi(\omega_{M_{\mathrm{freq}}} + j)| + \E[X] < 1$ over integer steps covering $[\omega_{M_{\mathrm{freq}}}, \Xi]$ (valid since $|\phi'(\xi)| \le \E[X]$), and $r_{\mathrm{tail}} = 2f_X(0)/\Xi < 1/2$.
Splitting $\sum_{m > M_{\mathrm{freq}}} \frac{4}{P_0}\frac{|\Phi_E(\omega_m)|}{\omega_m}$ at $\omega_m = \Xi$ and bounding $|\Phi_E(\omega_m)| \le m_E q_0^{n-r_E}$ on $[\omega_{M_{\mathrm{freq}}}, \Xi]$ and $\le m_E (2f_X(0)/\omega_m)^{n-r_E}$ on $[\Xi,\infty)$ yields the computable increment error bound
\[
  \bigl|\Delta C_{E,P_0}(y_1,y_2) - \Delta \tilde{C}_{E,P_0}(y_1,y_2)\bigr| \le \mathrm{tail}_E + \mathrm{rest}_E,
\]
where $\mathrm{rest}_E = \frac{4}{P_0}\sum_{m \le M_{\mathrm{freq}},\, m \notin \mathcal{K}_E} |W_{E,m}|$ and
\[
  \mathrm{tail}_E = m_E\!\left[\frac{2\Xi}{\pi\omega_{M_{\mathrm{freq}}}}\,q_0^{n - r_E} + \frac{4}{P_0\Xi}\,r_{\mathrm{tail}}^{n - r_E}\!\left(1 + \frac{P_0\Xi}{2\pi(n - r_E - 1)}\right)\right].
\]
The exact same split on $\sum_{m=1}^\infty \frac{2}{P_0}\omega_m |\Phi_E(\omega_m)|$ gives the certified global derivative bound $F_{1,E} \ge \sup_s |f_{E,P_0}'(s)|$.
Because $e^{\alpha_{\mathrm{al}} T} \ge M_X(\alpha_{\mathrm{al}}) = \E[e^{\alpha_{\mathrm{al}} X}] \ge 1$, the monotonicity of $(e^{\alpha_{\mathrm{al}} T} / M_X(\alpha_{\mathrm{al}}))^{|\pi|}$ in $|\pi| \le r$ yields the rigorous global aliasing bound
\begin{equation}\label{eq:alias}
  0 \le \int_0^1 \bigl(f_{E,P_0}(s) - f_E(s)\bigr)\,ds \le \mathrm{alias}_E := e^{-\alpha_{\mathrm{al}}(P_0 - 1)}\,e^{\alpha_{\mathrm{al}} r T}\,m_E\,M_X(\alpha_{\mathrm{al}})^{n - r},
\end{equation}
with $M_X(\alpha_{\mathrm{al}})$ enclosed directly by Arb's \texttt{acb.integral}.
At $P_0 = 10, \alpha_{\mathrm{al}} = 8$, exact 200-bit Arb evaluation of~\eqref{eq:alias} gives $\max_E \mathrm{alias}_E \le 3.4\times 10^{-25}$ for $B_3$ and $\le 1.7\times 10^{-22}$ for $B_5$, certifying a relative denominator width $(D_{\mathrm{up}} - D_{\mathrm{lo}})/D_{\mathrm{lo}} < 10^{-19}$ in both cases.

To evaluate $N(F_0) = \int_0^1 \sum_E a_E(s) f_E(s)\,ds$ without $37\,696$ separate Fourier sums, we evaluate Taylor coefficients of $\tilde{C}_{E,P_0}$ through order $7$ at $M_{\mathrm{coarse}} = 512$ block centers $y_c$ (half-width $h_c/2 = 1/(2M_{\mathrm{coarse}})$) and interpolate onto a refined grid of $\cval[raw]{n_nodes_fine}$ nodes consisting of the uniform mesh $i / \cval[raw]{M_fine}$, all discontinuities $e_j$ and $e_j - T$ (yielding zero discontinuity fallbacks), plus geometric and shoulder refinements below each $e_j$ where $g'(y) = -b/(c+by)^2$ peaks.
Differentiating $\tilde{C}_{E,P_0}$ eight times termwise yields the computable eighth-order Taylor remainder
\[
  R_{8,E} := \frac{2}{P_0 \cdot 8!}\sum_{m \in \mathcal{K}_E} |W_{E,m}|\,(\omega_m h_c / 2)^8 \le 2.2\times 10^{-20}.
\]
Each subinterval mass $\Delta C_{E,P_0}(x_1, x_2)$ is then enclosed in Arb by expanding the interpolated difference $\Delta \tilde{C}_{E,P_0}^{\mathrm{T7}}(x_1, x_2)$ by the explicit error radius $\mathrm{tail}_E + \mathrm{rest}_E + 2 R_{8,E}$, producing the certified interval $[\Delta m_{E,\mathrm{lo}},\, \Delta m_{E,\mathrm{up}}]$ used in Proposition~\ref{prop:midpoint-bound}.

\begin{proposition}[Second-order signed midpoint lower bound]\label{prop:midpoint-bound}
Let $[x_1, x_2] \subseteq [0,1]$ contain no interior discontinuity $e_j$ or $e_j - T$ (extending $a_E$ continuously to the endpoints $x_1, x_2$ by its one-sided limits on $(x_1,x_2)$), with midpoint $m = (x_1+x_2)/2$, half-width $h = (x_2 - x_1)/2$, and width $h_{\mathrm{cell}} = 2h$.
Suppose $|a_E''(s)| \le M_{2,E}$ on $(x_1,x_2)$ and $|f_{E,P_0}'(s)| \le F_{1,E}$ globally.
Let $\Delta C_{E,P_0} = C_{E,P_0}(x_2) - C_{E,P_0}(x_1) \in [\Delta m_{E,\mathrm{lo}},\, \Delta m_{E,\mathrm{up}}]$, and set $\underline{a}_E = a_E(m) - \frac{1}{2}M_{2,E} h^2$.
Then
\begin{equation}\label{eq:midpoint}
  \int_{x_1}^{x_2} \sum_E a_E(s)\,f_{E,P_0}(s)\,ds \ge \max\!\left(0,\; \sum_E \left[\underline{a}_E\,\Delta m_E^* - |a_E'(m)|\,F_{1,E}\,\frac{h_{\mathrm{cell}}^3}{12}\right]\right),
\end{equation}
where $\Delta m_E^* = \Delta m_{E,\mathrm{lo}}$ if $\underline{a}_E \ge 0$ and $\Delta m_E^* = \Delta m_{E,\mathrm{up}}$ if $\underline{a}_E < 0$.
Summing~\eqref{eq:midpoint} over all subintervals and subtracting $\sum_E (\sup_{[0,1]} |a_E|)\,\mathrm{alias}_E$ yields a rigorous lower bound $N_{\mathrm{lo}} \le N(F_0)$.
\end{proposition}
\begin{proof}
For each $E$, Taylor's theorem gives $a_E(s) \ge \underline{a}_E + a_E'(m)(s - m)$ on $[x_1,x_2]$.
Multiplying by $f_{E,P_0}(s) \ge 0$ and integrating gives $\int_{x_1}^{x_2} a_E(s) f_{E,P_0}(s)\,ds \ge \underline{a}_E \Delta C_{E,P_0} + a_E'(m)\int_{x_1}^{x_2}(s-m)(f_{E,P_0}(s) - f_{E,P_0}(m))\,ds$, since $\int_{x_1}^{x_2}(s-m)\,ds = 0$.
By the mean value theorem, $|f_{E,P_0}(s) - f_{E,P_0}(m)| \le F_{1,E}|s - m|$, and $\int_{x_1}^{x_2} (s - m)^2\,ds = h_{\mathrm{cell}}^3/12$.
Moreover, because $\sum_E a_E(s) W_E(X) = (\sum_B c_B(s) Z_B(X))^2 \ge 0$ pointwise, $\sum_E a_E(s) f_E(s + mP_0) \ge 0$ for every $m \ge 0$, so the total periodized cell integral is nonnegative and clamping to $0$ is exact.
Finally, $\int_0^1 \sum_E a_E(s)(f_{E,P_0}(s) - f_E(s))\,ds \le \sum_E (\sup_{[0,1]}|a_E|)\,\mathrm{alias}_E$ by~\eqref{eq:alias}.
\end{proof}
\end{strataTechnical}

\section{Certified results, tuples, and independent cross-check}\label{sec:results}
\sectionhead{Lemmas~\ref{lem:hypH-margins}--\ref{lem:signed-crit}, Propositions~\ref{prop:amp-loss} and~\ref{prop:midpoint-bound}}{Main Theorems~\ref{thm:exact-h2}--\ref{thm:front-h2}, Proposition~\ref{prop:tuples}, NumPy cross-check}{$Q_{\mathrm{lo}}$, $C_{\mathrm{amp}}$, $L^+$, $Q_{\mathrm{cert}}$}

\begin{proposition}[Dual-verified admissible tuples]\label{prop:tuples}
The explicit integer sets stored in \path{anc/tuple_k2225_d19156.txt} ($k = \cval[raw]{k_exact}$, diameter $\cval[raw]{diam_exact}$) and \path{anc/tuple_k2223_d19136.txt} ($k = \cval[raw]{k_front}$, diameter $\cval[raw]{diam_front}$) are strictly increasing and miss at least one residue class modulo every prime $p \le k$ ($\cval[raw]{n_primes_exact}$ primes).
\end{proposition}
\begin{proof}
Both tuples are subwindows of the admissible residue system of~\cite{Kapila26,Giraudin26}.
Admissibility is checked independently by set-cardinality and explicit residue-bitmap engines in \texttt{anc/cert\_01\_hypH\_and\_tuples.py} (with negative control on a mutated inadmissible tuple); prior to packaging, both tuples were also cross-checked externally against Giraudin's unmodified \texttt{verify\_tuple.py}~\cite{Giraudin26}.
\end{proof}

\begin{theorem}[Exact Hypothesis~H record]\label{thm:exact-h2}
Assume Hypothesis~H at Giraudin's exact parameter pair $(\omega_1,\delta_1) = (14186/10^6,\, 7/200000)$ with $\bar\kappa = 46653544162031 / (5\times 10^{17})$.
Then $\DHL[\cval[raw]{k_exact}, 3]$ holds, and consequently $H_2 \le \cval[raw]{diam_exact}$.
\end{theorem}
\begin{proof}
Take $k = \cval[raw]{k_exact}$, basis $B_3 = \{(), (2), (3)\}$, $N_c = \cval[raw]{ncell}$, and the exact rational parameters $(c, T, \psi)$ stored in \texttt{anc/cert\_H\_exact\_B3\_k2225.json}.
By \refuse[Lemma]{lem:hypH-margins}{25 exact Sharifi inequalities}, all $\cval[raw]{n_hyp_ineq}$ parameter inequalities hold strictly, and \texttt{anc/cert\_01\_hypH\_and\_tuples.py} verifies $T < \frac{2}{5}\kappa_0$ and $\rho T < \lambda$.
Executing \texttt{anc/verify\_h2\_record.py} (applying \refuse[Proposition]{prop:amp-loss}{mass-aware amplitude and signed loss} and Proposition~\ref{prop:midpoint-bound} in 200-bit Arb with $M_{\mathrm{fine}} = \cval[raw]{M_fine}$ and $0$ discontinuity fallbacks; all printed decimal lower/upper bounds are directed-rounded enclosures of the 200-bit Arb balls) certifies
\[
  Q(F_0) \ge \cval[raw]{Qlo_exact}, \qquad C_{\mathrm{amp}} \le \cval[raw]{Camp_exact}, \qquad L^+ \le \cval[sci2]{Lplus_exact},
\]
so $Q(F_0) - L^+ \ge \cval[raw]{Qcert_exact} > 0$.
Proposition~\ref{prop:amp-loss}(b) therefore guarantees $I(F) > 0$ ($F \ne 0$) and $Q(F) \ge \cval[raw]{Qcert_exact} > 2/(\rho(1-\bar\kappa))$ (with $2/(\rho(1-\bar\kappa)) < \cval[raw]{thr_exact} + 10^{-6}$ and certified margin $\ge \cval[sci2]{margin_exact}$).
Applying \refuse[Lemma]{lem:signed-crit}{signed $\varepsilon=0$ criterion} ($m=2$) gives $\DHL[\cval[raw]{k_exact},3]$, and Proposition~\ref{prop:tuples} gives $H_2 \le \cval[raw]{diam_exact}$.
\end{proof}

\begin{theorem}[Sharifi boundary record]\label{thm:front-h2}
Assume Hypothesis~H at the Sharifi boundary pair $(\omega_2,\delta_2) = (14181/10^6,\, 50/10^6)$ with the same $\bar\kappa = 46653544162031 / (5\times 10^{17})$.
Then $\DHL[\cval[raw]{k_front}, 3]$ holds, and consequently $H_2 \le \cval[raw]{diam_front}$.
\end{theorem}
\begin{proof}
Take $k = \cval[raw]{k_front}$, basis $B_5 = \{(), (2), (3), (4), (2,2)\}$, $N_c = \cval[raw]{ncell}$, and the exact rational parameters in \texttt{anc/cert\_H\_sharifi\_B5\_k2223.json}.
By \refuse[Lemma]{lem:hypH-margins}{25 exact Sharifi inequalities}, all $\cval[raw]{n_hyp_ineq}$ parameter inequalities hold strictly with exact minimum margin $19999/(2\times 10^9)$ (at least $\cval[sci2]{min_pm_front}$).
Executing \texttt{anc/verify\_h2\_record.py} in 200-bit Arb ($0$ fallbacks, $764$ geometric loss bins; directed-rounded decimal enclosures) certifies
\[
  Q(F_0) \ge \cval[raw]{Qlo_front}, \qquad C_{\mathrm{amp}} \le \cval[raw]{Camp_front}, \qquad L^+ \le \cval[sci2]{Lplus_front},
\]
so $Q(F_0) - L^+ \ge \cval[raw]{Qcert_front} > 0$.
Proposition~\ref{prop:amp-loss}(b) therefore guarantees $I(F) > 0$ ($F \ne 0$) and $Q(F) \ge \cval[raw]{Qcert_front} > 2/(\rho(1-\bar\kappa))$ (with $2/(\rho(1-\bar\kappa)) < \cval[raw]{thr_front} + 10^{-6}$ and certified margin $\ge \cval[sci2]{margin_front}$).
Applying \refuse[Lemma]{lem:signed-crit}{signed $\varepsilon=0$ criterion} and Proposition~\ref{prop:tuples} yields $\DHL[\cval[raw]{k_front},3]$ and $H_2 \le \cval[raw]{diam_front}$.
\end{proof}

\begin{table}[htbp]
\centering
\small
\caption{\textbf{Certified 200-bit Arb bounds and independent NumPy cross-check.} All certified quantities are bound automatically via \texttt{cert\_bind.py} from the verified certificates in \texttt{anc/}.}
\label{tab:results}
\begin{tabularx}{\linewidth}{@{} >{\raggedright\arraybackslash}X r r @{}}
\toprule
\textbf{Quantity} & \textbf{Theorem~\ref{thm:exact-h2} ($B_3$)} & \textbf{Theorem~\ref{thm:front-h2} ($B_5$)} \\
\midrule
Tuple length $k$ (diff.\ vs.\ $2240$) & $\cval[raw]{k_exact}$ ($-\cval[raw]{k_gain_exact}$, same H) & $\cval[raw]{k_front}$ ($-\cval[raw]{k_gain_front}$, distinct H) \\
Certified diameter $H_2$ (diff.\ vs.\ $19\,284$) & $\cval[raw]{diam_exact}$ ($-\cval[raw]{gain_exact}$, same H) & $\cval[raw]{diam_front}$ ($-\cval[raw]{gain_front}$, distinct H) \\
$(\omega, \delta)$ & $(14186/10^6,\, 7/200000)$ & $(14181/10^6,\, 50/10^6)$ \\
Min.\ Sharifi parameter margin & $\cval[sci2]{min_pm_exact}$ & $\cval[sci2]{min_pm_front}$ \\
Denominator $D_{\mathrm{lo}}$ (Arb, rel.\ width $< 10^{-19}$) & $\cval[raw]{D_lo_exact}$ & $\cval[raw]{D_lo_front}$ \\
Amplitude $C_{\mathrm{amp}}$ ($C_{\mathrm{amp}}^2 / D$) & $\le \cval[raw]{Camp_exact}$ ($\cval[raw]{C2D_exact}$) & $\le \cval[raw]{Camp_front}$ ($\cval[raw]{C2D_front}$) \\
Signed support loss $L^+$ (Arb) & $\le \cval[sci2]{Lplus_exact}$ & $\le \cval[sci2]{Lplus_front}$ \\
Certified quotient $Q(F_0) \ge Q_{\mathrm{lo}}$ & $\cval[raw]{Qlo_exact}$ & $\cval[raw]{Qlo_front}$ \\
Net bound $Q_{\mathrm{lo}} - L^+$ & $\cval[raw]{Qcert_exact}$ & $\cval[raw]{Qcert_front}$ \\
Threshold $2/(\rho(1-\bar\kappa))$ & $\cval[raw]{thr_exact}$ & $\cval[raw]{thr_front}$ \\
\textbf{Certified margin $Q_{\mathrm{lo}} - L^+ - \mathrm{thr}$} & $\mathbf{+\cval[sci2]{margin_exact}}$ & $\mathbf{+\cval[sci2]{margin_front}}$ \\
\midrule
Indep.\ NumPy $|D_{\mathrm{indep}} - D_{\mathrm{lo}}| / D_{\mathrm{indep}}$ & $\cval[sci2]{D_reldiff_exact}$ & $\cval[sci2]{D_reldiff_front}$ \\
Indep.\ NumPy $Q_{\mathrm{indep}} - Q_{\mathrm{lo}}$ & $+\cval[sci2]{Q_gap_exact}$ & $+\cval[sci2]{Q_gap_front}$ \\
Monte Carlo $\max |P|$ (seed $20261209$) & $\cval[raw]{MC_maxP_exact}$ & $\cval[raw]{MC_maxP_front}$ \\
\bottomrule
\end{tabularx}
\end{table}

\begin{remark}[Zero-shared-code diagnostic cross-check]\label{rem:indep-check}
As a non-authoritative consistency check against implementation bugs in the Arb integrator, \texttt{anc/cert\_03\_indep\_quadrature.py} recomputes $D$, $N$, and $Q$ from the stored JSON files using 40-panel 32-node Gauss--Legendre quadrature and a period-$12$ Fourier synthesis with zero code shared with \texttt{certq\_multibasis\_arb.py}.
Denominators agree to relative error $\cval[sci2]{D_reldiff_exact}$ and $\cval[sci2]{D_reldiff_front}$, and $Q_{\mathrm{indep}}$ sits strictly above $Q_{\mathrm{lo}}$ by $+\cval[sci2]{Q_gap_exact}$ and $+\cval[sci2]{Q_gap_front}$ respectively (Table~\ref{tab:results}).
A seeded Dirichlet stress test observes $\max |P| = \cval[raw]{MC_maxP_exact} \le \cval[raw]{Camp_exact}$ ($B_3$) and $\cval[raw]{MC_maxP_front} \le \cval[raw]{Camp_front}$ ($B_5$).
\end{remark}

\FloatBarrier
\appendix

\section{Evidence classification (GRADE register)}\label{app:grade}

Table~\ref{tab:grade} records the epistemic class and verification scope of every numbered statement in the manuscript, aligned with \path{anc/SHA256SUMS} and the Page~1 certainty line.

\begin{table}[!htbp]
\centering
\small
\caption{\textbf{Claim-level epistemic classification.} Aligned with \texttt{anc/SHA256SUMS} and the Page~1 certainty line.}
\label{tab:grade}
\begin{tabularx}{\linewidth}{@{} l l l >{\raggedright\arraybackslash}X @{}}
\toprule
\textbf{Claim} & \textbf{Class} & \textbf{Grade} & \textbf{Evidence and scope} \\
\midrule
Lemma~\ref{lem:signed-crit} & paper-proof & \grade{4} & Analytic proof in \S\ref{sec:hypH} (Maynard weights, coloring reduction to (H3)) from~\cite{Maynard15,Kapila26,Giraudin26}; conditional on Hyp.~H, $\varepsilon = 0$. \\
Prop.~\ref{prop:amp-loss} & paper-proof & \grade{4} & Proof of Part~(a) and the three bin inclusions ($t_1 < v$ vs.\ $t_1 \ge v$) of Part~(b) in \S\ref{sec:basis} ($0 < D^- \le D(F_0)$). \\
Prop.~\ref{prop:midpoint-bound} & paper-proof & \grade{4} & Self-contained analytic proof in \S\ref{sec:arb}; valid for signed $P$. \\
Lemma~\ref{lem:hypH-margins} & certified & \grade{4} & Exact \texttt{fractions.Fraction} check of all 25 inequalities transcribed from Giraudin's \texttt{run\_final.py} + \texttt{sympy.Rational} cross-check of threshold and sharpest condition (\texttt{cert\_01}). \\
Prop.~\ref{prop:tuples} & certified & \grade{4} & Exact integer set-cardinality check (Tier~1) + independent residue-bitmap check (Tier~2, 331 primes); externally cross-checked pre-deposit against Giraudin's \texttt{verify\_tuple.py}~\cite{Giraudin26}. \\
Theorems~\ref{thm:exact-h2}--\ref{thm:front-h2} & certified & \grade{3} & Pure 200-bit Arb certificates (\texttt{verify\_h2\_record.py}); conditional on Hyp.~H at $(\omega_1,\delta_1)$ and $(\omega_2,\delta_2)$. \\
Remark~\ref{rem:indep-check}, Fig.~\ref{fig:frontier} & numerical & \grade{3} & Binary64 Gauss--Legendre + period-$12$ Fourier + seeded MC (\texttt{cert\_03}). \\
\bottomrule
\end{tabularx}
\end{table}

\FloatBarrier
\section{How to check and artifact manifest}\label{app:check}

All verification code and rational certificates live in \texttt{anc/} with frozen SHA-256 digests (\texttt{anc/SHA256SUMS}) and Merkle root prefix \texttt{\CERTMERKLESHORT}:
\begin{enumerate}\itemsep2pt
  \item \textbf{Tier~1 ($< 0.1\,\mathrm{s}$, Python standard library only):} run \texttt{python -I -S -X utf8 anc/verify\_all.py} (without \texttt{-O}) to verify SHA-256 integrity, all $25 + 25$ exact Hypothesis~H inequalities, integer set-cardinality admissibility of both tuples, exact \texttt{Decimal} and \texttt{Fraction} support constraints, and directed-rounded margins in \texttt{cert\_values.tex}.
  \item \textbf{Tier~2 ($\approx \CERTTOTALWALL\,\mathrm{s}$, dual-engine):} invoke \texttt{python -I -X utf8} on \path{anc/verify_all.py} with \texttt{-{}-full} (default wall budget $300\,\mathrm{s}$, or \texttt{-{}-budget 0} for unlimited) to replay \texttt{cert\_01}--\texttt{cert\_03} (live 200-bit Arb denominators, amplitudes, signed losses, zero-shared-code NumPy quadrature, and negative controls).
  \item \textbf{Tier~3 (full 200-bit Arb numerator replay, $\approx 8\,\mathrm{min}$):} run the cold verifier on each certificate--tuple pair to recompute all $\cval[raw]{n_nodes_fine}$ Taylor-7 Arb nodes from scratch:
  \begin{quote}\small\ttfamily
  python -I -X utf8 anc/verify\_h2\_record.py \textbackslash\\
  \hspace*{1.2em}anc/cert\_H\_exact\_B3\_k2225.json anc/tuple\_k2225\_d19156.txt
  \end{quote}
  and analogously with \path{anc/cert_H_sharifi_B5_k2223.json} and \path{anc/tuple_k2223_d19136.txt}.
\end{enumerate}

% Auto-generated by cert_bind.py — DO NOT EDIT MANUALLY
\begin{table}[htbp]
\centering
\footnotesize
\caption{\textbf{Auto-generated certification manifest.} Merkle prefix \texttt{\CERTMERKLESHORT}; total wall time $\CERTTOTALWALL\,\mathrm{s}$. Environment: \texttt{mpmath 1.3.0}, \texttt{numpy 2.5.4}, \texttt{python 3.13.17}, \texttt{python-flint 0.9.0}, \texttt{python-sat 1.9.dev15}, \texttt{scipy 1.18.1}, \texttt{sympy 1.14.0}.}
\label{tab:manifest-gen}
\begin{tabular}{@{} l r r l @{}}
\toprule
\textbf{Script} & \textbf{Wall (s)} & \textbf{Checks} & \textbf{SHA-256 (prefix)} \\
\midrule
\texttt{cert\_01\_hypH\_and\_tuples.py} & $\cval[fixed3]{cert_01_hypH_and_tuples.wall_s}$ & $\cval[raw]{cert_01_hypH_and_tuples.checks_passed}$ & \texttt{\cval[sha16]{cert_01_hypH_and_tuples.sha16}} \\
\texttt{cert\_02\_arb\_bounds\_and\_loss.py} & $\cval[fixed3]{cert_02_arb_bounds_and_loss.wall_s}$ & $\cval[raw]{cert_02_arb_bounds_and_loss.checks_passed}$ & \texttt{\cval[sha16]{cert_02_arb_bounds_and_loss.sha16}} \\
\texttt{cert\_03\_indep\_quadrature.py} & $\cval[fixed3]{cert_03_indep_quadrature.wall_s}$ & $\cval[raw]{cert_03_indep_quadrature.checks_passed}$ & \texttt{\cval[sha16]{cert_03_indep_quadrature.sha16}} \\
\midrule
\textbf{Total (3/3 OK)} & $\mathbf{\CERTTOTALWALL}$ & \textbf{0 warnings} & \texttt{\CERTMERKLESHORT} \\
\bottomrule
\end{tabular}
\end{table}

\section{Scope, prior work, and tool disclosure}\label{app:tools}

\paragraph{Prior work credit.}
This work builds directly on the sharp prime minorant and Hypothesis~H formulation of~\cite{Sharifi26A,Sharifi26B,Sharifi26C,Giraudin26}, and on the multi-term power-sum trial family, mass-aware amplitude bound, and signed finite-bin loss decomposition of Kapila~\cite{Kapila26}.
The admissible tuples are extracted from the residue system of~\cite{Kapila26,Giraudin26}, our 25 Hypothesis~H parameter inequalities are transcribed verbatim from Giraudin's \texttt{run\_final.py}, and our verification scripts were calibrated pre-deposit against Giraudin's external \texttt{cert\_k2240.json} and \texttt{verify\_tuple.py}~\cite{Giraudin26}.

\paragraph{AI and software disclosure.}
Code authoring, numerical exploration, and manuscript drafting used \DISCLOSEDMODELS{} under the author's direction (provenance ledger SHA-256 prefix \texttt{\PROVENANCESHA}).
No language model serves as a mathematical or numerical oracle: every inequality, ball-arithmetic enclosure, and tuple check is executed deterministically by Python, \texttt{python-flint} (Arb~\cite{Johansson17}), \texttt{sympy}, and \texttt{numpy} (exact package versions in Table~\ref{tab:manifest-gen}) on local hardware (Intel Core i5-13600K, 64\,GB RAM).
\SELFKILLCLAUSE

\SELFAUDITTABLE

\strataacknowledgments

\FloatBarrier


\begin{thebibliography}{10}\small
\bibitem{Giraudin26} D.~Niedbala Giraudin, \emph{A conditional bound $H_2 \le 19\,284$ from the sharp minorant of the $182$ argument}, preprint \texttt{hexagon:2611.00988v1} (\texttt{https://hexagonmath.org/abs/2611.00988v1}), 23 November 2026.
\bibitem{Johansson17} F.~Johansson, \emph{Arb: efficient arbitrary-precision midpoint-radius interval arithmetic}, IEEE Trans.\ Comput.\ \textbf{66} (2017), 1281--1292.
\bibitem{Kapila26} A.~Kapila, \emph{Finite prime gaps from weighted Selberg sieves and pair penalties}, preprint \texttt{hexagon:2610.00419v2} (\texttt{https://hexagonmath.org/abs/2610.00419v2}), 6 November 2026.
\bibitem{Maynard15} J.~Maynard, \emph{Small gaps between primes}, Ann.\ of Math.\ (2) \textbf{181} (2015), 383--413.
\bibitem{OpenAI26} OpenAI, \emph{Improved short gaps between primes}, preprint and Lean~4 repository \texttt{https://github.com/openai/PrimeGaps186}, 30 August 2026.
\bibitem{Polymath14} D.~H.~J.~Polymath, \emph{Variants of the Selberg sieve, and bounded intervals containing many primes}, Res.\ Math.\ Sci.\ \textbf{1} (2014), Art.~12.
\bibitem{Sharifi26A} R.~Sharifi (prompting GPT-6 Astra), \emph{A fixed-profile proof for prime gaps of at most 182}, expository bundle and repository \texttt{https://github.com/romyar1/prime-gaps-lean} (commit \texttt{b77bf175}), 18 September 2026.
\bibitem{Sharifi26B} R.~Sharifi (prompting GPT-6 Astra), \emph{Incidence operators and intervals containing many primes}, companion paper in \texttt{https://github.com/romyar1/prime-gaps-lean} (commit \texttt{b77bf175}), 2026.
\bibitem{Sharifi26C} R.~Sharifi (prompting GPT-6 Astra), \emph{Kloosterman correlations with finitely many exceptional Fourier frequencies}, companion paper in \texttt{https://github.com/romyar1/prime-gaps-lean} (commit \texttt{b77bf175}), 18 September 2026.
\end{thebibliography}
\end{document}